\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{upquote}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{tcolorbox}
\usepackage{xurl}
\usepackage[
  colorlinks=true,
  linkcolor=blue!55!black,
  citecolor=blue!55!black,
  urlcolor=blue!55!black,
  pdftitle={Feedback Strictly Increases Fixed-Length Zero-Error Capacity on Blackwell's Binary Multiplying Channel},
  pdfauthor={}
]{hyperref}
\usepackage{cleveref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Cze}{C_{\mathrm{ze}}}
\newcommand{\Cnf}{C_{\mathrm{nf}}}
\newcommand{\lcode}[1]{\texttt{\detokenize{#1}}}
\newcommand{\lean}[1]{\nolinkurl{#1}}
\newcommand{\1}{\mathbf{1}}
\DeclareMathOperator{\slope}{slope}
\DeclareMathOperator{\silent}{silent}
\DeclareMathOperator{\Source}{Source}

\title{Feedback Strictly Increases Fixed-Length Zero-Error Capacity on Blackwell's Binary Multiplying Channel}
\author{}
\date{December 2026}

\begin{document}
\maketitle

\begin{tcolorbox}[
  colback=gray!6,
  colframe=gray!45,
  boxrule=0.5pt,
  arc=2pt,
  left=7pt,
  right=7pt,
  top=5pt,
  bottom=5pt,
  fontupper=\small
]
\textbf{Provenance and Machine-Checked Verification Disclosure.}
Both the underlying Lean~4 formalization in the Truth Mines archive~\cite{truthMinesRepo} and this manuscript were generated by AI systems; no human author is claimed. Toru Tanaka sponsors the archive deposit and makes no claim of authorship or of an independent line-by-line human mathematical audit. This manuscript is released under CC~BY~4.0 with attribution to the Truth Mines Contributors (the pinned Lean~4 source repository is released under the MIT License).

The six principal claims listed in Section~\ref{sec:formalization} (corresponding to Theorems~\ref{thm:main-achieve}--\ref{thm:main-converse} and Corollary~\ref{cor:main-gain}) and the intermediate lemmas in the forms needed to prove them are formally verified in Lean~4 (\lean{leanprover/lean4:v4.35.0}, Mathlib commit \lean{56a005855ea17e0b0958f73ec801ae140b0a1679}) at pinned repository commit \lean{3d93cf6a9c2c20f209cea3c90e942c64b6782185} (package directory Git tree \lean{80eedaf6f2fbc42b7110bc9b007c932872eb4f23}). Analytical context remarks (such as Remark~\ref{rem:fixed-point}) and minor expository reformulations of auxiliary combinators are clearly noted as such. The target \lean{TruthMines.Results.BlackwellFeedback.Solution} builds cleanly (2,334 Lake jobs, zero \lcode{sorry}, zero custom axioms) across 15 package modules (1,224 lines) and 26 transitive Truth Mines dependency modules (3,168 lines; 41 modules / 4,392 lines combined). Each of the six public theorems in \lean{Solution.lean} depends solely on the standard Lean axioms (\lcode{propext}, \lcode{Classical.choice}, \lcode{Quot.sound}); the integer checks underlying the logarithm certificates use kernel reduction (\lcode{decide +kernel}), introducing no external compiler-trust axioms.
\end{tcolorbox}

\begin{abstract}
We prove that noiseless causal feedback strictly increases the symmetric fixed-length zero-error capacity of Blackwell's binary multiplying channel (BMC), where in each channel use two terminals transmit bits $x, y \in \{0,1\}$ and both observe the common product $x \wedge y$. First, we construct an explicit self-bootstrapping family of deterministic fixed-length adaptive protocols based on constant-weight-$1/3$ silence sets, bidirectional union-size branching, finite deterministic list coloring via a counting union bound, and pairwise coordinate-distinguishing resolution tables. Starting from symmetric time sharing at rate $1/2$ bits per channel use, five certified bootstrap iterations yield a fixed-length zero-error symmetric rate of $0.5972$ bits per use, proving $\Cze \ge 0.5972$. Second, to make the separation completely self-contained, we present and formalize a proof of the sharp nonadaptive bound $\ln|A| + \ln|B| \le 2n\ln(3/2)$ for every block-length-$n$ nonadaptive zero-error code on the BMC---matching Tolhuizen's achievability construction and Fang and Huang's cancellative-pair theorem---via matrix scaling and a vacant-mask entropy argument at insertion odds $2$, yielding $\Cnf \le \log_2(3/2) \approx 0.58496$. Combining both bounds proves $\Cnf + 0.0122 < \Cze$. All six principal claims, finite combinatorics, entropy inequalities, and dyadic logarithm certificates are machine-checked in Lean~4.
\end{abstract}

\section{Introduction}\label{sec:intro}

Blackwell's binary multiplying channel (BMC), suggested by David Blackwell and introduced by Shannon~\cite{shannon1961} as a canonical deterministic two-way channel, connects two terminals over a sequence of discrete rounds. In each channel use, terminal~1 transmits a bit $x \in \{0,1\}$, terminal~2 transmits a bit $y \in \{0,1\}$, and both terminals immediately observe the common deterministic output $s = x \wedge y$. The two terminals hold independent messages $(a,b) \in A \times B$ and wish to exchange them over $n$ channel uses.

Even after six decades, the BMC displays sharp distinctions among its capacity notions:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
  \item \emph{Vanishing-error adaptive capacity.} Shannon~\cite{shannon1961} established an inner bound whose symmetric rate is approximately $0.61695$ bits per use, and Schalkwijk~\cite{schalkwijk1982} showed that adaptive feedback coding strictly exceeds Shannon's inner bound. Subsequent fixed-length vanishing-error and discrete strategy constructions were developed extensively in the Eindhoven school~\cite{vanOverveld1988,vanOverveld1991,bloemen1996}.
  \item \emph{Nonadaptive fixed-length zero-error capacity ($\Cnf$).} When each terminal commits in advance to a block codeword of length $n$ independent of observed outputs, requiring zero-error recovery for every message pair $(a,b) \in A \times B$ is equivalent to asking that both encoders are injective and the zero-coordinate sets of their codewords form a \emph{cancellative pair} of set families (or equivalently, that the indexed families of zero-coordinate sets satisfy cancellativity in each argument). Tolhuizen~\cite{tolhuizen2000} constructed nonadaptive zero-error codes asymptotically achieving the symmetric rate $\log_2(3/2) \approx 0.5849625$ bits per use, and Fang and Huang~\cite{fangHuang2026} recently proved the matching converse $|\mathcal{A}||\mathcal{B}| \le (9/4)^n$, establishing $\Cnf = \log_2(3/2)$.
  \item \emph{Adaptive fixed-length zero-error capacity ($\Cze$).} Here both terminals may choose each transmitted bit adaptively as a deterministic function of their own message and all previously observed outputs, but the protocol must terminate after a single fixed block length $n$ and decode every message pair $(a,b) \in A \times B$ with probability of error strictly zero. Van Overveld~\cite[Sections~3.5--3.6, p.~98]{vanOverveld1991} formulated this fixed-length zero-error capacity region and noted how little was known about it; Bloemen~\cite[Section~2.7, p.~50 (PDF p.~61)]{bloemen1996} explicitly contrasted fixed-length zero-error strategy trees with variable-length zero-error and vanishing-error schemes.
\end{enumerate}

The purpose of this paper is to give a complete, self-contained, and machine-checked proof that noiseless feedback strictly increases the symmetric fixed-length zero-error capacity of Blackwell's BMC by more than $0.0122$ bits per use in each direction.

\begin{theorem}[Fixed-length adaptive achievability]\label{thm:main-achieve}
On Blackwell's binary multiplying channel, the symmetric rate $0.5972$ bits per channel use is fixed-length zero-error achievable with noiseless feedback. Consequently,
\[
  \Cze \;\ge\; 0.5972.
\]
\end{theorem}

\begin{theorem}[Nonadaptive embedding and sharp upper bound]\label{thm:main-converse}
Every nonadaptive fixed-length zero-error code $(u,v)$ of block length $n \in \N$ on finite nonempty message alphabets $A, B$ induces a deterministic adaptive protocol of block length $n$ exchanging $(a,b)$ with zero error, and satisfies
\[
  \ln|A| + \ln|B| \;\le\; 2n\ln(3/2).
\]
Consequently, the symmetric nonadaptive zero-error capacity satisfies
\[
  \Cnf \;\le\; \frac{\ln(3/2)}{\ln 2} = \log_2(3/2) \approx 0.5849625.
\]
\end{theorem}

\begin{corollary}[Strict feedback gain at zero error]\label{cor:main-gain}
On Blackwell's binary multiplying channel,
\[
  \Cnf + 0.0122 \;<\; \Cze.
\]
\end{corollary}

In the Truth Mines archive~\cite{truthMinesRepo}, the companion package \lean{TruthMines.Results.BlackwellPerfect} proves the adaptive fixed-length zero-error upper bound $\Cze \le 0.623$ bits per use. Together with Theorem~\ref{thm:main-achieve}, the symmetric fixed-length zero-error capacity of Blackwell's BMC is therefore bracketed within the interval
\[
  0.5972 \;\le\; \Cze \;\le\; 0.623.
\]
Our achievability proof of rate $0.5972$ does not depend on any converse argument; in the Lean formalization, \lean{BlackwellPerfect.Statement} supplies the shared definition of \lean{zeroErrorCapacity}, and \lean{BlackwellPerfect.Capacity} supplies the \lcode{BddAbove} bound ($0.623$) used when taking the supremum defining $\Cze$ (see Section~\ref{sec:formalization}).

\paragraph{Overview of methods and organization.}
Section~\ref{sec:model} defines deterministic fixed-length adaptive protocols (\lcode{Talk}), nonadaptive block codes (\lcode{NoFeedback}), and the basic protocol combinators (embedding, repetition, time sharing, padding, and cascading). Section~\ref{sec:silence} introduces the constant-weight-$1/3$ message alphabet $\Source(m) = \binom{[3m]}{m}$, analyzes the initial $3m$-use silence-set round that reveals the union $U = a \cup b$, proves the exact binomial message and list-size estimates, and handles the small-union branch ($|U| \le k$) by direct simultaneous intersection probing. Section~\ref{sec:resolve} handles the large-union branch ($|U| > k$): a deterministic finite-counting list-coloring lemma ensures that every color class inside each candidate neighborhood has size at most $L$ when colors are exchanged over an inner code of rate $r$ and length $k$, after which a $4t$-use request--reply protocol exchanges pairwise distinguishing coordinates and resolves both messages with zero error. Section~\ref{sec:bootstrap} derives the quantitative bootstrap criterion, constructs explicit finite block-length witnesses, and executes five kernel-certified bootstrap steps from $0.5$ to $0.5972$ via dyadic squaring certificates. Section~\ref{sec:nonadaptive} gives a completely self-contained proof of Theorem~\ref{thm:main-converse} and Corollary~\ref{cor:main-gain} via matrix scaling, the vacant-mask mixture at insertion odds $2$, an elementary calculus proof of the local inequality $h(x) + 2x\ln 2 \le \varphi(2x)$, and the binary-entropy tangent at $1/3$. Section~\ref{sec:formalization} records the Lean~4 module inventory, formal statements, build audit, and trust boundary.

\paragraph{Conventions.}
Throughout, $\N = \{0, 1, 2, \dots\}$, $\ln$ denotes the natural logarithm, and $\log_2(x) = \ln x / \ln 2$. For $x \in [0,1]$, $h(x) = -x\ln x - (1-x)\ln(1-x)$ denotes binary entropy in nats (with $0\ln 0 = 0$), and $h_2(x) = h(x)/\ln 2$ denotes binary entropy in bits. For $z \ge 0$, we write $\varphi(z) = (1+z)\ln(1+z) - z\ln z$. For $n \in \N$, we write $[n] = \{0,1,\dots,n-1\}$ (matching Lean's \lcode{Fin n}, with $[0] = \emptyset$) and identify $\{0,1\}$ with \lcode{Bool} via $0 \leftrightarrow \lcode{false}$ and $1 \leftrightarrow \lcode{true}$.

\section{Protocol Model and Fixed-Length Combinators}\label{sec:model}

We formalize fixed-length adaptive communication on the BMC inductively as a depth-$n$ decision tree.

\begin{definition}[Fixed-length adaptive protocol]\label{def:talk}
Let $A, B, C, D$ be types and $f : A \to B \to C$, $g : A \to B \to D$ be target decoding functions. A \emph{deterministic fixed-length protocol of length $n$} computing $(f,g)$, written $\mathrm{Talk}_n(f,g)$, is defined inductively on $n \in \N$:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item For $n = 0$, a protocol consists of local decoders $p : A \to C$ and $q : B \to D$ such that $p(a) = f(a,b)$ and $q(b) = g(a,b)$ for all $(a,b) \in A \times B$.
  \item For $n + 1$, a protocol consists of first-round bit encoders $u : A \to \{0,1\}$ and $v : B \to \{0,1\}$, together with two continuation protocols $T_0, T_1$ of length $n$ computing $(f_0, g_0)$ and $(f_1, g_1)$ respectively, such that for all $(a,b) \in A \times B$, setting $s = u(a) \wedge v(b) \in \{0,1\}$, we have $f_s(a,b) = f(a,b)$ and $g_s(a,b) = g(a,b)$.
\end{itemize}
\end{definition}

When $A = B$, an \emph{exact symmetric exchange} of length $n$ on alphabet $A$ is a witness to
\[
  \mathrm{Exact}(A,n) \;:=\; \mathrm{Talk}_n\bigl((a,b) \mapsto b,\; (a,b) \mapsto a\bigr).
\]
More generally, for a binary relation $E \subseteq A \times A$, we write $\mathrm{On}(E,n)$ for the existence of a protocol $\mathrm{Talk}_n(f,g)$ with $f, g : A \to A \to A$ satisfying $f(a,b) = b$ and $g(a,b) = a$ whenever $E(a,b)$ holds. Clearly $\mathrm{On}(A \times A, n)$ implies $\mathrm{Exact}(A,n)$ (in Lean, \lcode{Exact.of_on}).

\begin{definition}[Zero-error capacities with and without feedback]\label{def:capacities}
\leavevmode
\begin{enumerate}[leftmargin=2em,itemsep=3pt]
  \item A rate $r \in \R$ is \emph{zero-error achievable with feedback} (\lcode{ZeroErrorAchievable r}) if for every $\varepsilon > 0$ and every $N \in \N$, there exist $n \ge N$ and positive integers $a, b \ge 1$ such that
  \[
    \ln a \;\ge\; (r - \varepsilon) n \ln 2, \qquad \ln b \;\ge\; (r - \varepsilon) n \ln 2,
  \]
  and there exist $f : [a] \to [b] \to [b]$, $g : [a] \to [b] \to [a]$, and a protocol $\mathrm{Talk}_n(f,g)$ with $f(x,y) = y$ and $g(x,y) = x$ for all $(x,y) \in [a] \times [b]$. The symmetric fixed-length zero-error feedback capacity is
  \[
    \Cze \;:=\; \sup \{ r \in \R : r \text{ is zero-error achievable with feedback} \}.
  \]
  \item A pair of block encoders $u : A \to \{0,1\}^n$ and $v : B \to \{0,1\}^n$ is a \emph{nonadaptive zero-error code} (\lcode{NoFeedback u v}) if, writing $\operatorname{out}(x,y) \in \{0,1\}^n$ for the coordinatewise AND $(x_i \wedge y_i)_{i \in [n]}$, the map $b \mapsto \operatorname{out}(u(a), v(b))$ is injective for every $a \in A$, and the map $a \mapsto \operatorname{out}(u(a), v(b))$ is injective for every $b \in B$.
  \item A rate $r \in \R$ is \emph{nonadaptively zero-error achievable} (\lcode{NoFeedbackAchievable r}) if for every $\varepsilon > 0$ and $N \in \N$, there exist $n \ge N$ and $a, b \ge 1$ with $\ln a, \ln b \ge (r - \varepsilon)n\ln 2$ and a nonadaptive zero-error code $(u,v)$ on $[a] \times [b]$ of length $n$. The symmetric nonadaptive zero-error capacity is
  \[
    \Cnf \;:=\; \sup \{ r \in \R : r \text{ is nonadaptively zero-error achievable} \}.
  \]
\end{enumerate}
\end{definition}

Note that in Definition~\ref{def:talk}, a protocol is allowed to branch on every observed output bit $s \in \{0,1\}$, even on histories unreachable for any message pair; this is harmless and cleanly handled by providing dummy continuations on unreachable histories. We now collect the basic compositional lemmas used throughout the construction (\lean{Exact.lean} and \lean{Separation.lean}).

\begin{proposition}[Protocol combinators]\label{prop:combinators}
Let $A, B$ be types and $n, k, \ell \in \N$.
\begin{enumerate}[label=(\alph*),leftmargin=2.2em,itemsep=2pt]
  \item \emph{Nonadaptive embedding (\lcode{NoFeedback.protocol}).} If $A, B$ are nonempty and $(u,v)$ is a nonadaptive zero-error code of length $n$ on $A \times B$, then there exists a protocol $\mathrm{Talk}_n((a,b)\mapsto b,\,(a,b)\mapsto a)$.
  \item \emph{Relabeling (\lcode{Exact.relabel}).} If $\iota : A' \hookrightarrow A$ is injective and $\mathrm{Exact}(A, n)$ holds (with $A'$ nonempty), then $\mathrm{Exact}(A', n)$ holds.
  \item \emph{Repetition (\lcode{Exact.repeat}).} If $\mathrm{Exact}(A, \ell)$ holds, then for every $b \in \N$, $\mathrm{Exact}(A^b, b\ell)$ holds.
  \item \emph{Time sharing (\lcode{bits}, \lcode{small}).} For every $n \in \N$, $\mathrm{Exact}(\{0,1\}^n, 2n)$ holds. Consequently, if $A$ is finite and nonempty with $|A| \le 2^n$, then $\mathrm{Exact}(A, 2n)$ holds.
  \item \emph{Padding (\lcode{extend}, \lcode{On.mono}).} If $\mathrm{On}(E, k)$ holds and $k \le n$, then $\mathrm{On}(E, n)$ holds.
  \item \emph{Cascading (\lcode{cascade}).} Given encoders $u, v : A \to \{0,1\}^n$ and, for each public output word $w \in \{0,1\}^n$, a length-$k$ continuation protocol $T(w)$ witnessing $\mathrm{On}(E_w, k)$ where $E_w = \{(a,b) : E(a,b) \text{ and } \operatorname{out}(u(a),v(b)) = w\}$, there is a protocol witnessing $\mathrm{On}(E, n+k)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Sending $u(a)$ and $v(b)$ coordinate-by-coordinate over $n$ rounds computes the common output word $w = \operatorname{out}(u(a), v(b))$ (\lcode{talk_word}). Since $b \mapsto \operatorname{out}(u(a),v(b))$ is injective for each $a$ and $B$ is nonempty, it admits a left inverse $f_a : \{0,1\}^n \to B$; symmetrically, $a \mapsto \operatorname{out}(u(a),v(b))$ admits a left inverse $g_b : \{0,1\}^n \to A$. Post-composing the leaf decoders with $(f_a, g_b)$ yields $\mathrm{Talk}_n((a,b)\mapsto b,\,(a,b)\mapsto a)$.

(b) Pre-composing every encoder with $\iota$ and post-composing leaf decoders with a left inverse of $\iota$ (which exists because $A'$ is nonempty) preserves exact decoding.

(c) Proceed by induction on $b$. For $b = 0$, $A^0$ is a subsingleton so length $0$ suffices. Given $\mathrm{Exact}(A, \ell)$ and $\mathrm{Exact}(A^b, b\ell)$, sequentially running the protocol on the head coordinate and then on the remaining $b$ coordinates yields $\mathrm{Exact}(A^{b+1}, (b+1)\ell)$.

(d) To exchange one bit in $2$ uses, in round~1 terminal~1 sends its bit while terminal~2 sends $1$ (revealing terminal~1's bit to both), and in round~2 terminal~1 sends $1$ while terminal~2 sends its bit. Repeating $n$ times gives $\mathrm{Exact}(\{0,1\}^n, 2n)$. If $|A| \le 2^n$, then there is an injection $A \hookrightarrow \{0,1\}^n$, so (b) gives $\mathrm{Exact}(A, 2n)$.

(e) Prepend $n - k$ dummy rounds in which both terminals transmit $0$ and pass the same continuation on both branches (\lcode{extend} prepends $j$ rounds to any \lcode{Talk}, and \lcode{On.mono} applies this to $j = n - k$).

(f) For each $w \in \{0,1\}^n$, choose a specific witness $\mathrm{Talk}_k(f_w, g_w)$ to $\mathrm{On}(E_w, k)$. By induction on $n$, \lcode{cascade} in \lean{Exact.lean} combines any family of length-$k$ protocols indexed by $w \in \{0,1\}^n$ with the length-$n$ transmission of $(u,v)$: at $n = 0$ the unique output word is the empty word; for $n+1$, transmit the head bits $u(a)_0, v(b)_0$, observe $s = u(a)_0 \wedge v(b)_0$, and recurse on the tail words. (In the formalization, this \lcode{On}-level assembly is performed via choice in \lcode{construct} in \lean{Union.lean}.)
\end{proof}

\section{Constant-Weight Silence Sets and Bidirectional Branching}\label{sec:silence}

The heart of our adaptive protocol is a two-phase exchange on a constant-weight message alphabet of density $1/3$. Fix an integer $m \ge 1$ and define the message alphabet
\[
  \Source(m) \;:=\; \bigl\{ a \subseteq [3m] : |a| = m \bigr\},
\]
so that $|\Source(m)| = \binom{3m}{m} \ge 1$.

\subsection{The initial silence-set round}

For each $a \in \Source(m)$, define its \emph{silence codeword} $\sigma(a) \in \{0,1\}^{3m}$ by
\[
  \sigma(a)_j \;:=\; \begin{cases} 0 & \text{if } j \in a, \\ 1 & \text{if } j \notin a. \end{cases}
\]
Because $a$ is precisely the zero set $\{j \in [3m] : \sigma(a)_j = 0\}$, the map $\sigma : \Source(m) \to \{0,1\}^{3m}$ is injective. In phase~1 ($3m$ channel uses), terminal~1 sends $\sigma(a)$ and terminal~2 sends $\sigma(b)$. For every coordinate $j \in [3m]$,
\[
  \sigma(a)_j \wedge \sigma(b)_j = 0 \iff (j \in a \text{ or } j \in b) \iff j \in a \cup b.
\]
Hence the zero set of the public output word $\operatorname{out}(\sigma(a),\sigma(b))$ is exactly the union
\[
  U \;=\; a \cup b \;\subseteq\; [3m],
\]
which becomes common knowledge to both terminals after $3m$ channel uses.

For any subset $U \subseteq [3m]$ and $a \in \Source(m)$, define the \emph{neighbor set}
\[
  N_U(a) \;:=\; \bigl\{ b \in \Source(m) : a \cup b = U \bigr\}.
\]

\begin{lemma}[Recovery from intersection and degree bound]\label{lem:silence}
Let $a, b \in \Source(m)$ and $U \subseteq [3m]$.
\begin{enumerate}[label=(\alph*),leftmargin=2.2em,itemsep=2pt]
  \item If $a \cup b = U$, then $b$ is uniquely determined by $a$, $U$, and $a \cap b$: explicitly, $b = (U \setminus a) \cup (a \cap b)$, and if $b' \in \Source(m)$ satisfies $a \cup b' = U$ and $a \cap b' = a \cap b$, then $b' = b$.
  \item If $a \cup b = U$, then the intersection size satisfies $|a \cap b| = 2m - |U|$, and in particular $|U| \le 2m$. Consequently, $N_U(a) = \emptyset$ whenever $|U| > 2m$.
  \item Whenever $|U| \le 2m$,
  \[
    |N_U(a)| \;\le\; \binom{m}{2m - |U|}.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For any $x \in [3m]$, if $x \in b$ then either $x \in a \cap b$ or $x \in U \setminus a$; conversely, if $x \in U \setminus a$ then $x \in a \cup b$ and $x \notin a$, so $x \in b$. Thus $b = (U \setminus a) \cup (a \cap b)$.

(b) By inclusion--exclusion, $|U| + |a \cap b| = |a \cup b| + |a \cap b| = |a| + |b| = 2m$, so $|a \cap b| = 2m - |U| \ge 0$, whence $|U| \le 2m$. If $|U| > 2m$, no $b \in \Source(m)$ can satisfy $a \cup b = U$, so $N_U(a) = \emptyset$.

(c) Assume $|U| \le 2m$ and consider the map $\psi : N_U(a) \to \binom{a}{2m - |U|}$ defined by $\psi(b) = a \cap b$. By (b), every $b \in N_U(a)$ satisfies $|a \cap b| = 2m - |U|$ and $a \cap b \subseteq a$. By (a), $\psi$ is injective. Since $|a| = m$, the codomain has cardinality $\binom{m}{2m - |U|}$, proving $|N_U(a)| \le \binom{m}{2m - |U|}$.
\end{proof}

\subsection{Binomial message and list-size estimates}

We next record the two elementary non-asymptotic binomial bounds from \lean{Binomial.lean}.

\begin{lemma}[Binomial estimates]\label{lem:binomial}
Let $m \ge 1$.
\begin{enumerate}[label=(\alph*),leftmargin=2.2em,itemsep=2pt]
  \item \emph{Message-count lower bound.} $3^{3m} \le (3m + 1)\,2^{2m}\,\binom{3m}{m}$, and consequently
  \[
    \ln |\Source(m)| \;=\; \ln\binom{3m}{m} \;\ge\; (3\ln 3 - 2\ln 2)\,m - \ln(3m+1).
  \]
  \item \emph{List-size upper bound.} For every $w \in (0, 1/2]$ and every integer $0 \le i \le wm$,
  \[
    \ln\binom{m}{i} \;\le\; m \cdot \slope(w), \qquad \text{where } \slope(w) \;:=\; \ln\frac{1}{1-w} + w\ln\frac{1-w}{w} \;=\; h(w).
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $0 \le j \le 3m$, set $T_j = 2^{3m - j}\binom{3m}{j}$. Using the identity $(j+1)\binom{3m}{j+1} = (3m - j)\binom{3m}{j}$, we have
\[
  2(j+1)\,T_{j+1} \;=\; (3m - j)\,T_j \qquad (0 \le j < 3m).
\]
For $j < m$, $3m - j \ge 2m + 1 > 2(j+1)$, so $T_j \le T_{j+1}$. For $j \ge m$, $3m - j \le 2m < 2(j+1)$, so $T_{j+1} \le T_j$. Hence $T_j \le T_m = 2^{2m}\binom{3m}{m}$ for all $0 \le j \le 3m$. Summing over $j = 0, 1, \dots, 3m$ yields
\[
  3^{3m} \;=\; (1 + 2)^{3m} \;=\; \sum_{j=0}^{3m} T_j \;\le\; (3m + 1)\,2^{2m}\,\binom{3m}{m}.
\]
Taking natural logarithms gives the stated lower bound.

(b) Since $0 \le i \le wm \le m/2 \le m$, expanding $1 = (w + (1-w))^m$ by the binomial theorem and keeping only the $i$-th nonnegative term gives
\[
  \binom{m}{i} w^i (1-w)^{m-i} \;\le\; 1.
\]
Multiplying by $(1-w)^{-m} ((1-w)/w)^i > 0$ gives $\binom{m}{i} \le (1-w)^{-m} ((1-w)/w)^i$. Taking natural logarithms and using $\ln((1-w)/w) \ge 0$ (since $0 < w \le 1/2$) together with $i \le wm$ yields
\[
  \ln\binom{m}{i} \;\le\; m\ln\frac{1}{1-w} + i\ln\frac{1-w}{w} \;\le\; m\Bigl(\ln\frac{1}{1-w} + w\ln\frac{1-w}{w}\Bigr) \;=\; m\,h(w). \qedhere
\]
\end{proof}

\subsection{The small-union branch: direct intersection probing}

After observing $U = a \cup b$, we branch on whether $|U| \le k$ or $|U| > k$, where $k \in \N$ is a chosen phase-2 budget. When $|U| \le k$, both terminals can determine $a \cap b$ directly in $k$ channel uses without using any prior code.

\begin{lemma}[Small-union direct probing, \lcode{intersection} in \lean{Union.lean}]\label{lem:small-union}
Let $U \subseteq [3m]$ and $k \in \N$ satisfy $|U| \le k$. Then there is a protocol witnessing $\mathrm{On}\bigl(\{(a,b) \in \Source(m)^2 : a \cup b = U\},\, k\bigr)$.
\end{lemma}

\begin{proof}
Since $|U| \le k$, there exists an injection $e : U \hookrightarrow [k]$. Define $u, v : \Source(m) \to \{0,1\}^k$ by setting, for each $j \in [k]$,
\begin{align*}
  u(a)_j &\;:=\; \begin{cases} 1 & \text{if } j = e(x) \text{ for some } x \in U \cap a, \\ 0 & \text{otherwise,} \end{cases} \\
  v(b)_j &\;:=\; \begin{cases} 1 & \text{if } j = e(x) \text{ for some } x \in U \cap b, \\ 0 & \text{otherwise.} \end{cases}
\end{align*}
Transmitting $u(a)$ and $v(b)$ simultaneously over $k$ channel uses produces the common output word $w = \operatorname{out}(u(a),v(b)) \in \{0,1\}^k$. Fix a default element $a_0 \in \Source(m)$. Given private input $a$ and observed word $w$, terminal~1 forms the subset $S(a, w) := (U \setminus a) \cup \{x \in U : w_{e(x)} = 1\}$ and outputs $S(a,w)$ if $|S(a,w)| = m$, or $a_0$ otherwise (a total decoder into $\Source(m)$); terminal~2 applies the symmetric decoder. Whenever $a \cup b = U$, for every $x \in U$ we have $w_{e(x)} = 1$ iff $x \in a \cap b$, so $S(a,w) = (U \setminus a) \cup (a \cap b) = b \in \Source(m)$ by Lemma~\ref{lem:silence}(a), and symmetrically terminal~2 recovers $a$.
\end{proof}

\section{Deterministic List Coloring and Short-List Disambiguation}\label{sec:resolve}

When the observed union $U$ is large ($|U| > k$), direct probing would exceed the budget $k$, but the intersection size $i = 2m - |U|$ is small ($i + k < 2m$), so the neighbor sets $N_U(a)$ and $N_U(b)$ have cardinality at most $D = \binom{m}{i}$. To resolve $(a,b)$ in $k + 4t$ uses, we first color $\Source(m)$ into an alphabet $\mathcal{C}$ admitting a length-$k$ exact exchange protocol so that every color class inside every $N_U(a)$ has size at most $L$, and then resolve the remaining list of size at most $L$ in $4t$ channel uses.

\subsection{Deterministic list coloring by finite counting}

\begin{lemma}[Deterministic list coloring, \lcode{coloring} in \lean{Lists.lean}]\label{lem:coloring}
Let $A, I, \mathcal{C}$ be finite types with $|\mathcal{C}| > 0$, let $s : I \to 2^A$ be a family of subsets of $A$ with $|s(i)| \le D$ for every $i \in I$, and let $L \in \N$. If
\[
  |I| \cdot D^{L+1} \;<\; |\mathcal{C}|^L,
\]
then there exists a function $f : A \to \mathcal{C}$ such that for every $i \in I$ and every $c \in \mathcal{C}$,
\[
  \bigl|\{ a \in s(i) : f(a) = c \}\bigr| \;\le\; L.
\]
\end{lemma}

\begin{proof}
If $|A| < L + 1$, then every subset of $A$ already has size at most $L$, so any coloring $f : A \to \mathcal{C}$ satisfies the conclusion. Assume therefore that $|A| \ge L + 1$.

For any subset $t \subseteq A$ with $|t| = L + 1$ and any color $c \in \mathcal{C}$, the cylinder
\[
  \mathcal{B}(t, c) \;:=\; \bigl\{ f : A \to \mathcal{C} \;\big|\; f(x) = c \text{ for all } x \in t \bigr\}
\]
is in bijection with functions $A \setminus t \to \mathcal{C}$, and therefore has cardinality $|\mathcal{C}|^{|A| - (L+1)}$.

Call a coloring $f : A \to \mathcal{C}$ \emph{bad} if there exist $i \in I$ and $c \in \mathcal{C}$ such that $|\{a \in s(i) : f(a) = c\}| > L$. Every bad coloring belongs to $\mathcal{B}(t, c)$ for some $i \in I$, some $c \in \mathcal{C}$, and some $(L+1)$-element subset $t \subseteq s(i)$. Note that for all $d, r \in \N$, $\binom{d}{r} \le d^r$ (if $r > d$ then $\binom{d}{r} = 0 \le d^r$, and if $r \le d$ then $r!\binom{d}{r} = \prod_{j=0}^{r-1}(d - j) \le d^r$). Hence the number of $(L+1)$-element subsets of $s(i)$ is $\binom{|s(i)|}{L+1} \le |s(i)|^{L+1} \le D^{L+1}$. Summing the sizes of all bad cylinders over $i \in I$, $c \in \mathcal{C}$, and $t \in \binom{s(i)}{L+1}$, the total number of bad colorings is at most
\[
  \sum_{i \in I} \sum_{c \in \mathcal{C}} \sum_{t \in \binom{s(i)}{L+1}} |\mathcal{C}|^{|A| - (L+1)}
  \;\le\; |I| \cdot |\mathcal{C}| \cdot D^{L+1} \cdot |\mathcal{C}|^{|A| - (L+1)}
  \;=\; \bigl(|I| \cdot D^{L+1}\bigr) \cdot |\mathcal{C}|^{|A| - L}.
\]
Because $|I| \cdot D^{L+1} < |\mathcal{C}|^L$ and $|\mathcal{C}|^{|A| - L} > 0$, this upper bound is strictly less than $|\mathcal{C}|^{|A|} = |\mathcal{C}^A|$. Therefore at least one coloring $f : A \to \mathcal{C}$ is not bad, and satisfies $|\{a \in s(i) : f(a) = c\}| \le L$ for all $i \in I$ and $c \in \mathcal{C}$.
\end{proof}

Crucially, Lemma~\ref{lem:coloring} is completely deterministic: given the public union $U$, both terminals agree in advance on a fixed good coloring $f_U : \Source(m) \to \mathcal{C}$ for the family $\{N_U(a) : a \in \Source(m)\}$. There is no shared randomness and zero probability of failure.

\subsection{Short-list resolution via pairwise distinguishing coordinates}

We first record the single-list distinguishing lemma (\lcode{separate} in \lean{Resolve.lean}) and then combine it with Lemma~\ref{lem:coloring} to obtain the exact symmetric short-list resolution protocol (\lcode{by_bins} in \lean{Resolve.lean}).

\begin{lemma}[Short-list resolution, \lcode{separate} and \lcode{by_bins} in \lean{Resolve.lean}]\label{lem:resolve}
Let $A$ be a finite nonempty type equipped with an injective binary encoding $\operatorname{code} : A \hookrightarrow \{0,1\}^{n_0}$ ($n_0 \ge 1$), and define the request and reply alphabets
\[
  \mathrm{Request}(n_0, L) \;:=\; \bigl([L] \times [L]\bigr) \to [n_0],
  \qquad
  \mathrm{Reply}(L) \;:=\; \bigl([L] \times [L]\bigr) \to \{0,1\}.
\]
\begin{enumerate}[label=(\alph*),leftmargin=2.2em,itemsep=2pt]
  \item \emph{Single-list disambiguation (\lcode{separate}).} For any $L \in \N$ and any subset $T \subseteq A$ with $|T| \le L$, there exist a request table $r_T \in \mathrm{Request}(n_0, L)$ and a total decoder $\mathrm{dec}_T : \mathrm{Reply}(L) \to A$ such that for every $a \in T$, writing $\operatorname{readAt}(r_T, a) \in \mathrm{Reply}(L)$ for the map $(p, q) \mapsto \operatorname{code}(a)_{r_T(p,q)}$, we have $\mathrm{dec}_T(\operatorname{readAt}(r_T, a)) = a$.
  \item \emph{Color-and-resolve protocol (\lcode{by_bins}).} Let $\mathcal{C}$ be a finite nonempty type admitting $\mathrm{Exact}(\mathcal{C}, k)$, let $s : A \to 2^A$ satisfy $|s(a)| \le D$ for all $a \in A$, and let $L, t \in \N$ satisfy
  \[
    |A| \cdot D^{L+1} \;<\; |\mathcal{C}|^L,
    \qquad
    L^2 \;\le\; t,
    \qquad
    n_0^{L^2} \;\le\; 2^t.
  \]
  Then there exists a protocol of length $k + 4t$ witnessing
  \[
    \mathrm{On}\bigl(\{(a,b) \in A \times A : b \in s(a) \text{ and } a \in s(b)\},\; k + 4t\bigr).
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $|T| \le L$, there is an injection $e : T \hookrightarrow [L]$. For each pair $(p, q) \in [L] \times [L]$: if there exist distinct $x, y \in T$ with $e(x) = p$ and $e(y) = q$, then by injectivity of $\operatorname{code}$ there is a coordinate $j \in [n_0]$ with $\operatorname{code}(x)_j \neq \operatorname{code}(y)_j$, and we set $r_T(p,q) := j$; otherwise we set $r_T(p,q) := 0 \in [n_0]$. Fix a default element $a_0 \in A$, and define the total decoder $\mathrm{dec}_T : \mathrm{Reply}(L) \to A$ by mapping $\rho \in \mathrm{Reply}(L)$ to an element $x \in T$ with $\operatorname{readAt}(r_T, x) = \rho$ if one exists, and to $a_0$ otherwise.

Now let $a \in T$, and suppose $x \in T$ satisfies $\operatorname{readAt}(r_T, x) = \operatorname{readAt}(r_T, a)$. Evaluating at $(p, q) = (e(x), e(a))$ gives $\operatorname{code}(x)_{r_T(e(x), e(a))} = \operatorname{code}(a)_{r_T(e(x), e(a))}$. By definition of $r_T$ and injectivity of $e$, this forces $x = a$. Hence $a$ is the unique element of $T$ matching $\operatorname{readAt}(r_T, a)$, so $\mathrm{dec}_T(\operatorname{readAt}(r_T, a)) = a$. (Notice that this argument works even when $L = 0$, in which case $T = \emptyset$ and the claim is vacuous.)

(b) By Lemma~\ref{lem:coloring} (with $I = A$), there exists a coloring $f : A \to \mathcal{C}$ such that for every $a \in A$ and $c \in \mathcal{C}$, the filtered set $T(a, c) := \{x \in s(a) : f(x) = c\}$ has size at most $L$. Applying (a) to each $T(a, c)$ provides a request table $r_{a,c} \in \mathrm{Request}(n_0, L)$ and a total decoder $\mathrm{dec}_{a,c} : \mathrm{Reply}(L) \to A$.

Since $|\mathrm{Request}(n_0, L)| = n_0^{L^2} \le 2^t$ and $|\mathrm{Reply}(L)| = 2^{L^2} \le 2^t$, Proposition~\ref{prop:combinators}(d) yields $\mathrm{Exact}(\mathrm{Request}(n_0, L), 2t)$ and $\mathrm{Exact}(\mathrm{Reply}(L), 2t)$. Composing three sequential exact exchanges of lengths $k$, $2t$, and $2t$ (totaling $k + 4t$ uses):
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
  \item \emph{Color exchange ($k$ uses):} using $\mathrm{Exact}(\mathcal{C}, k)$, terminal~1 sends $f(a)$ and terminal~2 sends $f(b)$.
  \item \emph{Request exchange ($2t$ uses):} using $\mathrm{Exact}(\mathrm{Request}(n_0, L), 2t)$, terminal~1 sends $r_{a, f(b)}$ and terminal~2 sends $r_{b, f(a)}$.
  \item \emph{Reply exchange ($2t$ uses):} terminal~1 forms $\rho_1 \in \mathrm{Reply}(L)$ defined by $\rho_1(p,q) := \operatorname{code}(a)_{r_{b, f(a)}(p,q)} \in \{0,1\}$, and terminal~2 forms $\rho_2 \in \mathrm{Reply}(L)$ defined by $\rho_2(p,q) := \operatorname{code}(b)_{r_{a, f(b)}(p,q)} \in \{0,1\}$. Using $\mathrm{Exact}(\mathrm{Reply}(L), 2t)$, both terminals exchange $(\rho_1, \rho_2)$.
\end{enumerate}
At the leaves, terminal~1 outputs $\mathrm{dec}_{a, f(b)}(\rho_2)$ and terminal~2 outputs $\mathrm{dec}_{b, f(a)}(\rho_1)$. Whenever $b \in s(a)$ and $a \in s(b)$, we have $b \in T(a, f(b))$ and $a \in T(b, f(a))$, so part~(a) guarantees $\mathrm{dec}_{a, f(b)}(\rho_2) = b$ and $\mathrm{dec}_{b, f(a)}(\rho_1) = a$.
\end{proof}

\subsection{Assembling the two branches}

Combining the $3m$-use silence-set round with Lemma~\ref{lem:small-union} and Lemma~\ref{lem:resolve}(b) yields a single fixed-length bootstrap step (\lean{Union.lean}).

\begin{theorem}[Bootstrap protocol assembly, \lcode{construct} in \lean{Union.lean}]\label{thm:construct}
Let $m, k, t, L \in \N$ with $m \ge 1$, and let $\mathcal{C}$ be a finite nonempty type admitting $\mathrm{Exact}(\mathcal{C}, k)$. Suppose that
\begin{enumerate}[label=(\roman*),leftmargin=2.4em,itemsep=2pt]
  \item $L^2 \le t$ and $(3m)^{L^2} \le 2^t$, and
  \item for every $i \in \N$ with $i + k \le 2m$,
  \[
    \binom{3m}{m} \binom{m}{i}^{L+1} \;<\; |\mathcal{C}|^L.
  \]
\end{enumerate}
Then there exists an exact symmetric exchange protocol $\mathrm{Exact}(\Source(m),\, 3m + k + 4t)$.
\end{theorem}

\begin{proof}
We apply Proposition~\ref{prop:combinators}(f) (\lcode{cascade}) using the length-$3m$ silence encoder $\sigma : \Source(m) \to \{0,1\}^{3m}$ on both sides. Given any public output word $w \in \{0,1\}^{3m}$, let $U = \{j \in [3m] : w_j = 0\}$; for any pair $(a,b) \in \Source(m)^2$, $\operatorname{out}(\sigma(a),\sigma(b)) = w$ holds if and only if $a \cup b = U$. It suffices to construct, for each $U \subseteq [3m]$, a continuation protocol of length $k + 4t$ witnessing $\mathrm{On}(\{(a,b) : a \cup b = U\},\, k + 4t)$. We split into three cases:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item \emph{Case 1: $|U| \le k$.} Lemma~\ref{lem:small-union} gives $\mathrm{On}(\{(a,b) : a \cup b = U\},\, k)$, and Proposition~\ref{prop:combinators}(e) pads it by $4t$ rounds to length $k + 4t$.
  \item \emph{Case 2: $k < |U| \le 2m$.} Set $i = 2m - |U|$, so $i + k < 2m$ (hence $i + k \le 2m$). By Lemma~\ref{lem:silence}(c), $|N_U(a)| \le \binom{m}{i}$ for every $a \in \Source(m)$. Since $|\Source(m)| = \binom{3m}{m}$ and $a \cup b = U$ implies $b \in N_U(a)$ and $a \in N_U(b)$, applying Lemma~\ref{lem:resolve}(b) with $s = N_U$, $D = \binom{m}{i}$, $n_0 = 3m$, and the injective silence encoding $\sigma : \Source(m) \hookrightarrow \{0,1\}^{3m}$ (using hypotheses~(i) and~(ii)) yields $\mathrm{On}(\{(a,b) : a \cup b = U\},\, k + 4t)$.
  \item \emph{Case 3: $|U| > 2m$.} By Lemma~\ref{lem:silence}(b), no pair $(a,b) \in \Source(m)^2$ satisfies $a \cup b = U$, so the condition is vacuous and any length-$(k+4t)$ protocol (e.g., sending $0$ everywhere with a constant decoder) witnesses $\mathrm{On}(\emptyset,\, k+4t)$. \qedhere
\end{itemize}
\end{proof}

\section{Explicit Five-Step Rate Bootstrap to \texorpdfstring{$0.5972$}{0.5972}}\label{sec:bootstrap}

We now turn Theorem~\ref{thm:construct} into an explicit quantitative rate-improvement operator (\lean{Step.lean}, \lean{Width.lean}, \lean{Rates.lean}, and \lean{Achieve.lean}).

\begin{definition}[Realized rate and bootstrap step]\label{def:realized-step}
A rate $r \in \R$ is \emph{realized} (\lcode{Realized r}) if there exist integers $\ell \ge 1$ and $a \ge 1$ with $\ln a \ge r \ell \ln 2$ and $\mathrm{Exact}([a], \ell)$.

Given rates $r, s \in \R$ and a threshold $w \in \R$, we say that $(r, s, w)$ satisfies the \emph{step criterion} (\lcode{Step r s w}) if $0 < w \le 1/2$ and
\begin{align}
  h(w) + 5\cdot 10^{-5}\ln 2 &\;\le\; r(2 - w)\ln 2, \label{eq:step-cond1} \\
  s\bigl(5 - w + 4\cdot 10^{-8}\bigr)\ln 2 &\;\le\; 3\ln 3 - \bigl(2 + 10^{-8}\bigr)\ln 2. \label{eq:step-cond2}
\end{align}
\end{definition}

Fix the list-size bound $L := 10^5$ (\lcode{limitSize}) and the ratio $m := 10^8 t$.

\begin{lemma}[Sufficiency of the step criterion, \lean{Step.lean}]\label{lem:step-enough}
Suppose $(r, s, w)$ satisfies the step criterion of Definition~\ref{def:realized-step} (in particular, $0 < w \le 1/2$ as well as \eqref{eq:step-cond1}--\eqref{eq:step-cond2}). Let $t, m, k$ be positive integers satisfying $m = 10^8 t$, $k = (2 - w)m$, and $3m + 1 \le 2^t$, and let $\mathcal{C}$ be a finite nonempty type with $\ln|\mathcal{C}| \ge rk\ln 2$. Then:
\begin{enumerate}[label=(\alph*),leftmargin=2.2em,itemsep=2pt]
  \item For every $i \in \N$ with $i + k \le 2m$, $\binom{3m}{m}\binom{m}{i}^{L+1} < |\mathcal{C}|^L$.
  \item The resulting message count satisfies $\ln|\Source(m)| \ge s(3m + k + 4t)\ln 2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) From $i + k \le 2m$ and $k = (2 - w)m$, we obtain $i \le wm$. Since $0 < w \le 1/2$, Lemma~\ref{lem:binomial}(b) gives $\ln\binom{m}{i} \le m\,h(w)$. Using also $\binom{3m}{m} \le 2^{3m}$ and $\binom{m}{i} \le 2^m$, we obtain
\begin{align*}
  \ln\binom{3m}{m} + (L+1)\ln\binom{m}{i}
  &\;\le\; 3m\ln 2 + L m\,h(w) + m\ln 2 \\
  &\;=\; L m\Bigl(h(w) + \frac{4}{L}\ln 2\Bigr).
\end{align*}
Since $L = 10^5$, we have $4/L = 4\cdot 10^{-5} < 5\cdot 10^{-5}$, and because $m > 0$ and $\ln 2 > 0$, \eqref{eq:step-cond1} implies
\begin{align*}
  \ln\binom{3m}{m} + (L+1)\ln\binom{m}{i}
  &\;<\; L m\bigl(h(w) + 5\cdot 10^{-5}\ln 2\bigr) \\
  &\;\le\; L r (2 - w) m \ln 2 \;=\; L r k \ln 2 \;\le\; L\ln|\mathcal{C}|.
\end{align*}
Exponentiating gives $\binom{3m}{m}\binom{m}{i}^{L+1} < |\mathcal{C}|^L$.

(b) Since $3m + 1 \le 2^t$ and $t = 10^{-8} m$, taking logarithms gives $\ln(3m+1) \le t\ln 2 = 10^{-8} m \ln 2$. By Lemma~\ref{lem:binomial}(a) and \eqref{eq:step-cond2},
\begin{align*}
  \ln|\Source(m)|
  &\;\ge\; (3\ln 3 - 2\ln 2)m - 10^{-8} m\ln 2 \\
  &\;=\; \bigl(3\ln 3 - (2 + 10^{-8})\ln 2\bigr)m \\
  &\;\ge\; s\bigl(5 - w + 4\cdot 10^{-8}\bigr)m\ln 2
   \;=\; s(3m + k + 4t)\ln 2. \qedhere
\end{align*}
\end{proof}

\begin{lemma}[Finite block-length witness and rate boost, \lean{Width.lean}]\label{lem:width-boost}
\leavevmode
\begin{enumerate}[label=(\alph*),leftmargin=2.2em,itemsep=2pt]
  \item For any positive integers $\ell, D, M$, setting $v := \ell(MD + 4)$ and $t := vD$ yields $\ell \mid t$, $D \le t$, $Mt + 1 \le 2^t$, and $(Mt)^D \le 2^t$.
  \item If $r$ is realized and $(r, s, d/1000)$ satisfies the step criterion for an integer $d \in \N$, then $s$ is realized.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) First, $n^2 \le 2^n$ for all integers $n \ge 4$ by induction: at $n = 4$, $4^2 = 16 = 2^4$; for $n \ge 4$, $n^2 - 2n - 1 = (n - 1)^2 - 2 \ge 7 > 0$, so $(n+1)^2 = n^2 + 2n + 1 \le 2n^2 \le 2^{n+1}$. Since $\ell \ge 1$, we have $v = \ell(MD + 4) \ge MD + 4 \ge 4$. Hence
\[
  Mt + 1 \;=\; MvD + 1 \;<\; (MD + 4)v \;\le\; v^2 \;\le\; 2^v.
\]
Because $D \ge 1$, we have $v \le vD = t$, so $Mt + 1 \le 2^v \le 2^t$, and raising $Mt \le 2^v$ to the $D$-th power gives $(Mt)^D \le (2^v)^D = 2^{vD} = 2^t$. Clearly $\ell \mid v \mid t$ and $D \le vD = t$. (In Lean, \lcode{width_at} states the existential version using this explicit witness $t = vD$.)

(b) Let $\ell, a \ge 1$ witness \lcode{Realized r}, so $\ln a \ge r \ell \ln 2$ and $\mathrm{Exact}([a], \ell)$ holds. Apply (a) with $M = 3\cdot 10^8$ and $D = L^2 = 10^{10}$ to obtain $t = j \ell$ with $j \ge 1$, $L^2 \le t$, $3\cdot 10^8 t + 1 \le 2^t$, and $(3\cdot 10^8 t)^{L^2} \le 2^t$. Set $m := 10^8 t \ge 1$. Since $d/1000 \le 1/2$, we have $d \le 500 < 2000$; set
\[
  b \;:=\; (2000 - d)\cdot 10^5 \cdot j, \qquad k \;:=\; b \ell, \qquad \mathcal{C} \;:=\; [a]^b.
\]
Then $k = (2000 - d)\cdot 10^5\cdot t = (2 - d/1000)m \ge 1$, $\mathcal{C}$ is finite and nonempty, $\mathrm{Exact}(\mathcal{C}, k)$ holds by Proposition~\ref{prop:combinators}(c), and $\ln|\mathcal{C}| = b\ln a \ge b r \ell \ln 2 = r k \ln 2$. By Lemma~\ref{lem:step-enough}(a) and Theorem~\ref{thm:construct}, $\mathrm{Exact}(\Source(m),\, 3m + k + 4t)$ holds. Relabeling $\Source(m)$ to $[|\Source(m)|]$ via Proposition~\ref{prop:combinators}(b) and applying Lemma~\ref{lem:step-enough}(b) shows that $s$ is realized.
\end{proof}

\subsection{Dyadic squaring certificates and the five bootstrap steps}

To verify \eqref{eq:step-cond1}--\eqref{eq:step-cond2} using kernel-checked natural-number arithmetic, the core module \lean{TruthMines.Core.InformationTheory.DyadicLog} defines repeated integer floor-squaring at fixed-point unit $u = S \cdot 2^{40}$ with decimal scale $S = 10^9$:
\[
  \operatorname{steps}_u(x, 0) = x, \qquad \operatorname{steps}_u(x, j+1) = \Bigl\lfloor \frac{\operatorname{steps}_u(x, j)^2}{u} \Bigr\rfloor.
\]
By induction on $j$ starting from $1 + z \le e^z$, whenever $x / u \le z/2^{40} + 1$, we have $\operatorname{steps}_u(x, 40)/u \le e^z$. Consequently, for positive integers $p, q$ and $x \in \N$:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item if $p u \le q\,\operatorname{steps}_u(u + x, 40)$, then $p/q \le e^{x/S}$, so $\ln(p/q) \le x/S$ (\lean{Grid.log_upper});
  \item if $x \le u$ and $q u \le p\,\operatorname{steps}_u(u - x, 40)$, then $q/p \le e^{-x/S}$, so $x/S \le \ln(p/q)$ (\lean{Grid.log_lower}).
\end{itemize}
In \lean{Rates.lean}, three global bounds are proved via \lcode{decide +kernel} checks on \lean{Grid.upper} and \lean{Grid.lower} combined with \lean{Grid.log_upper} and \lean{Grid.log_lower}:
\[
  0.69314717 \;\le\; \ln 2 \;\le\; 0.69314719, \qquad 1.09861227 \;\le\; \ln 3,
\]
together with upper bounds $x/10^9 \ge \ln\bigl(\frac{1000}{1000-d}\bigr)$ and $y/10^9 \ge \ln\bigl(\frac{1000-d}{d}\bigr)$ for each of the five thresholds $d \in \{270, 365, 382, 386, 387\}$ listed in Table~\ref{tab:steps}. The resulting linear real inequalities for \eqref{eq:step-cond1}--\eqref{eq:step-cond2} are then discharged inside Lean by \lcode{norm_num} and \lcode{linarith}.

\begin{table}[ht]
\centering
\caption{The five certified bootstrap iterations from time sharing ($r_0 = 0.5$) to $r_5 = 0.5972$ (\lean{Rates.lean}). Here $w = d/1000$, and $(x, y)$ are the kernel-checked integers at scale $10^9$ certifying $\ln(1/(1-w)) \le x/10^9$ and $\ln((1-w)/w) \le y/10^9$.}
\label{tab:steps}
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
Step & Input $r$ & Threshold $w = d/1000$ & Output $s$ & $x$ (for $\ln\frac{1}{1-w}$) & $y$ (for $\ln\frac{1-w}{w}$) \\
\midrule
1 & $0.5000$ & $0.270$ & $0.5820$ & $314{,}710{,}755$ & $994{,}622{,}586$ \\
2 & $0.5820$ & $0.365$ & $0.5940$ & $454{,}130{,}291$ & $553{,}727{,}656$ \\
3 & $0.5940$ & $0.382$ & $0.5965$ & $481{,}266{,}832$ & $481{,}067{,}859$ \\
4 & $0.5965$ & $0.386$ & $0.5970$ & $487{,}760{,}361$ & $464{,}157{,}569$ \\
5 & $0.5970$ & $0.387$ & $0.5972$ & $489{,}390{,}354$ & $459{,}940{,}253$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:main-achieve}]
By Proposition~\ref{prop:combinators}(d), $\mathrm{Exact}([2], 2)$ holds with $\ln 2 = 0.5 \cdot 2 \cdot \ln 2$, establishing \lcode{Realized 0.5} (\lcode{start}). Applying Lemma~\ref{lem:width-boost}(b) five times using the certified tuples of Table~\ref{tab:steps} yields \lcode{Realized 0.5972}: there exist $\ell, a \ge 1$ with $\ln a \ge 0.5972\,\ell\ln 2$ and $\mathrm{Exact}([a], \ell)$.

Finally, any realized rate $r$ is zero-error achievable (\lcode{Realized.achievable} in \lean{Achieve.lean}): given $\varepsilon > 0$ and $N \in \N$, set $n = N\ell \ge N$ (since $\ell \ge 1$) and $A_N = [a]^N$, so $|A_N| = a^N \ge 1$. Repeating the length-$\ell$ protocol $N$ times via Proposition~\ref{prop:combinators}(c) and relabeling $[a]^N \simeq [a^N]$ gives an exact exchange protocol of length $n$ on $[a^N] \times [a^N]$ with
\[
  \ln(a^N) \;=\; N\ln a \;\ge\; r(N\ell)\ln 2 \;\ge\; (r - \varepsilon) n \ln 2
\]
(since $\varepsilon N \ell \ln 2 \ge 0$, which holds for all $N \in \N$ including $N = 0$). Hence $0.5972$ is zero-error achievable with feedback. Since the set of zero-error achievable rates is bounded above (by $0.623$ via \lean{TruthMines.BMC.ZeroErrorAchievable.le} in \lean{BlackwellPerfect/Capacity.lean}), taking the supremum gives $\Cze \ge 0.5972$.
\end{proof}

\begin{remark}[Fixed point of the idealized recurrence]\label{rem:fixed-point}
If one drops the finite-block slack terms ($5\cdot 10^{-5}$, $4\cdot 10^{-8}$, $10^{-8}$) in \eqref{eq:step-cond1}--\eqref{eq:step-cond2}, the idealized bootstrap recurrence becomes $h_2(w) = r(2-w)$ and $s = (3\log_2 3 - 2)/(5 - w)$. On $(0, 1/2]$, $h_2(w)$ is continuous and strictly increasing with $\lim_{w \downarrow 0} h_2(w) = 0$ and $h_2(1/2) = 1$, while $(3\log_2 3 - 2)\frac{2 - w}{5 - w}$ is continuous and strictly decreasing from $\frac{2}{5}(3\log_2 3 - 2) \approx 1.102 > 0$ at $w = 0$ to $\frac{1}{3}(3\log_2 3 - 2) \approx 0.918 < 1$ at $w = 1/2$, so the equation $h_2(w) = (3\log_2 3 - 2)\frac{2 - w}{5 - w}$ has a unique fixed point at $w^* \approx 0.387427$, $r^* \approx 0.597256$ bits per use. Thus five certified iterations already reach within $6 \times 10^{-5}$ bits per use of the fixed point of this idealized recurrence. (This analytical remark provides context only and is not part of the formalized claims.)
\end{remark}

\section{Self-Contained Nonadaptive Upper Bound and Strict Feedback Gain}\label{sec:nonadaptive}

We now give a self-contained proof of Theorem~\ref{thm:main-converse} and Corollary~\ref{cor:main-gain}, following the scaled vacant-mask method of Fang and Huang~\cite{fangHuang2026} specialized to insertion odds $2$ (\lean{Sandglass}, \lean{Scalar.lean}, \lean{Cancellative.lean}, and \lean{Separation.lean}). Throughout this section we use local notation distinct from Sections~\ref{sec:silence}--\ref{sec:bootstrap}: $U_A : A \to 2^I$ and $U_B : B \to 2^I$ denote set-valued maps, $M \subseteq I$ denotes a random vacant mask (with realizations $S \subseteq I$), and $(X, Y)$ denotes a random pair in $A \times B$.

\subsection{Reduction from nonadaptive codes to cancellative pairs}

For a binary word $w \in \{0,1\}^n$, define its zero-coordinate set $\silent(w) := \{i \in [n] : w_i = 0\}$.

\begin{lemma}[Cancellativity of nonadaptive codes, \lcode{cancel}]\label{lem:cancel}
For any words $x, y, z \in \{0,1\}^n$, if $\silent(y) \setminus \silent(x) = \silent(z) \setminus \silent(x)$, then $\operatorname{out}(x,y) = \operatorname{out}(x,z)$. Consequently, if $(u,v)$ is a nonadaptive zero-error code of length $n$ on $A \times B$, then the set-valued maps $U_A = \silent \circ u : A \to 2^{[n]}$ and $U_B = \silent \circ v : B \to 2^{[n]}$ are cancellative in each argument:
\[
  \forall b \in B,\; a \mapsto U_A(a) \setminus U_B(b) \text{ is injective,}
  \qquad
  \forall a \in A,\; b \mapsto U_B(b) \setminus U_A(a) \text{ is injective.}
\]
\end{lemma}

\begin{proof}
Fix $i \in [n]$. If $x_i = 0$, then $x_i \wedge y_i = 0 = x_i \wedge z_i$. If $x_i = 1$, then $i \notin \silent(x)$, so $i \in \silent(y)$ iff $i \in \silent(y) \setminus \silent(x)$ iff $i \in \silent(z) \setminus \silent(x)$ iff $i \in \silent(z)$; hence $y_i = z_i$ and $x_i \wedge y_i = x_i \wedge z_i$. Thus $\operatorname{out}(x,y) = \operatorname{out}(x,z)$. The two injectivity statements follow immediately from Definition~\ref{def:capacities}(2) and symmetry of $\wedge$.
\end{proof}

\subsection{Matrix scaling and the vacant-mask mixture at odds 2}

Let $I$ be a finite set (possibly empty), let $A, B$ be finite nonempty sets, and let $U_A : A \to 2^I$ and $U_B : B \to 2^I$ be arbitrary maps. For $(a,b) \in A \times B$, let $\operatorname{vac}(a,b) := I \setminus (U_A(a) \cup U_B(b))$ denote the set of \emph{vacant} coordinates, and define the positive kernel
\[
  K(a,b) \;:=\; 3^{|\operatorname{vac}(a,b)|} \;\ge\; 1.
\]

\begin{lemma}[Uniform-marginal scaling, \lean{Sandglass.Scaling}]\label{lem:scaling}
There exist strictly positive weights $x : A \to (0,\infty)$ and $y : B \to (0,\infty)$ such that $P(a,b) := x_a y_b K(a,b)$ is a probability distribution on $A \times B$ whose marginals are uniform on $A$ and $B$:
\[
  \sum_{b \in B} P(a,b) = \frac{1}{|A|} \quad (\forall a \in A),
  \qquad
  \sum_{a \in A} P(a,b) = \frac{1}{|B|} \quad (\forall b \in B).
\]
\end{lemma}

\begin{proof}
Call a vector $x : A \to [0,\infty)$ \emph{feasible} if $\prod_{a \in A} x_a = 1$. Any feasible $x$ is strictly positive (else the product is $0$) and satisfies $\sum_{a \in A} x_a \ge |A| \ge 1$ because $\sum_{a \in A} (x_a - 1) \ge \sum_{a \in A} \ln x_a = \ln 1 = 0$. Define $F(x,y) = \sum_{a,b} x_a y_b K(a,b)$ and let $T = F(\mathbf{1}, \mathbf{1})$. Since $K(a,b) \ge 1$ and $\sum_b y_b \ge 1$, every feasible pair $(x,y)$ satisfies $x_a \le x_a \sum_b y_b \le F(x,y)$ for every $a \in A$, and symmetrically $y_b \le F(x,y)$ for every $b \in B$.

In particular, any feasible pair $(x,y)$ lying outside the box $[0,T]^A \times [0,T]^B$ must satisfy $F(x,y) > T$. Meanwhile, the compact feasible set $\{(x,y) \in [0,T]^A \times [0,T]^B : \prod_a x_a = \prod_b y_b = 1\}$ is nonempty (containing $(\mathbf{1}, \mathbf{1})$), so the continuous function $F$ attains its minimum on this compact set at some $(x^*, y^*)$ with $F(x^*,y^*) \le T$; hence $(x^*, y^*)$ is a global minimizer of $F$ over all feasible pairs. Let $r_a = \sum_b x^*_a y^*_b K(a,b) > 0$. For any $i \neq j$ in $A$, testing the feasible perturbation that multiplies $x^*_i$ by $\lambda = (r_i + r_j)/(2 r_i) > 0$ and $x^*_j$ by $\lambda^{-1}$ yields
\[
  r_i + r_j \;\le\; \lambda r_i + \lambda^{-1} r_j \;=\; \frac{r_i + r_j}{2} + \frac{2 r_i r_j}{r_i + r_j},
\]
which rearranges to $(r_i - r_j)^2 \le 0$, so $r_i = r_j$. Hence every row sum equals $F(x^*,y^*)/|A|$, and symmetrically every column sum equals $F(x^*,y^*)/|B|$. Rescaling $x_a := x^*_a / F(x^*,y^*)$ and $y_b := y^*_b$ gives the desired uniform marginals.
\end{proof}

Now expand $K(a,b) = (1 + 2)^{|\operatorname{vac}(a,b)|} = \sum_{S \subseteq \operatorname{vac}(a,b)} 2^{|S|}$. Notice that $S \subseteq \operatorname{vac}(a,b)$ if and only if $S \cap U_A(a) = \emptyset$ and $S \cap U_B(b) = \emptyset$. For every mask $S \subseteq I$, define the partition functions
\[
  Z_A(S) \;:=\; \sum_{\substack{a \in A \\ S \cap U_A(a) = \emptyset}} x_a,
  \qquad
  Z_B(S) \;:=\; \sum_{\substack{b \in B \\ S \cap U_B(b) = \emptyset}} y_b,
\]
and the mask probability distribution
\[
  \mu(S) \;:=\; 2^{|S|} Z_A(S) Z_B(S).
\]
Summing $\mu(S)$ over all $S \subseteq I$ recovers $\sum_{a,b} P(a,b) = 1$. For \emph{every} mask $S \subseteq I$ (matching \lean{Side.given} in \lean{Sandglass/Side.lean}), define probability distributions $P_A(\cdot \mid S)$ on $A$ and $P_B(\cdot \mid S)$ on $B$ by
\begin{align*}
  P_A(a \mid S) &\;:=\;
  \begin{cases}
    x_a\,\1_{S \cap U_A(a) = \emptyset} / Z_A(S) & \text{if } Z_A(S) > 0, \\
    1 / |A| & \text{if } Z_A(S) = 0,
  \end{cases} \\
  P_B(b \mid S) &\;:=\;
  \begin{cases}
    y_b\,\1_{S \cap U_B(b) = \emptyset} / Z_B(S) & \text{if } Z_B(S) > 0, \\
    1 / |B| & \text{if } Z_B(S) = 0.
  \end{cases}
\end{align*}
Because $x_a > 0$ and $y_b > 0$ for all $a, b$, $Z_A(S) = 0$ implies $\1_{S \cap U_A(a) = \emptyset} = 0$ for all $a \in A$ (and similarly for $B$). Consequently, the identities
\begin{equation}\label{eq:recover-raw}
  Z_A(S)\,P_A(a \mid S) \;=\; x_a\,\1_{S \cap U_A(a) = \emptyset},
  \qquad
  Z_B(S)\,P_B(b \mid S) \;=\; y_b\,\1_{S \cap U_B(b) = \emptyset}
\end{equation}
hold unconditionally for \emph{all} $S \subseteq I$, $a \in A$, and $b \in B$. Defining a random triple $(M, X, Y)$ on $2^I \times A \times B$ with joint law
\begin{align*}
  \Pr(M = S,\, X = a,\, Y = b)
  &\;:=\; \mu(S)\,P_A(a \mid S)\,P_B(b \mid S) \\
  &\;=\; 2^{|S|}\,x_a\,\1_{S \cap U_A(a) = \emptyset}\,y_b\,\1_{S \cap U_B(b) = \emptyset},
\end{align*}
we see that:
\begin{enumerate}[label=(\arabic*),leftmargin=2.2em,itemsep=2pt]
  \item conditional on $M = S$ (with $\mu(S) > 0$), $X$ and $Y$ are independent with laws $P_A(\cdot \mid S)$ and $P_B(\cdot \mid S)$;
  \item the marginal law of $(X,Y)$ is $P(a,b)$, whose marginals on $A$ and $B$ are uniform.
\end{enumerate}

For every mask $S \subseteq I$ and coordinate $i \in I$, define
\begin{align*}
  \alpha_i(S) &\;:=\; \sum_{a \in A} P_A(a \mid S)\,\1_{i \notin U_A(a)},
  \qquad
  \beta_i(S) \;:=\; \sum_{b \in B} P_B(b \mid S)\,\1_{i \notin U_B(b)}, \\
  q_i &\;:=\; \Pr(i \in M) \;=\; \sum_{S \ni i} \mu(S).
\end{align*}
For any function $f : [0,1]^2 \to \R$, define the \emph{coordinate-$i$ slice expectation}
\[
  \mathcal{S}_i[f] \;:=\; \sum_{S : i \notin S} \mu(S)\,f\bigl(\alpha_i(S),\, \beta_i(S)\bigr).
\]
Whenever $i \in S$ and $\mu(S) > 0$, we have $Z_A(S) > 0$ and $Z_B(S) > 0$, so every $a$ in the support of $P_A(\cdot \mid S)$ satisfies $i \notin U_A(a)$ and hence $\alpha_i(S) = 1$ (and similarly $\beta_i(S) = 1$). Thus if $f(1,1) = 0$, then $\mathcal{S}_i[f] = \mathbb{E}_M[f(\alpha_i(M), \beta_i(M))]$.

\begin{lemma}[Vacant-mask entropy relations, \lean{Sandglass}]\label{lem:vacant-mask}
Under the joint law $(M, X, Y)$ above, with all entropies in nats:
\begin{enumerate}[label=(\alph*),leftmargin=2.2em,itemsep=2pt]
  \item \emph{Mask marginal (\lcode{masked_eq}).} For every $i \in I$, $q_i = \mathcal{S}_i[(u,v) \mapsto 2uv]$.
  \item \emph{Chain rules (\lcode{mask_identity}).}
  \[
    \ln|A| + H(M \mid X) \;=\; H(M) + H(X \mid M),
    \qquad
    \ln|B| + H(M \mid Y) \;=\; H(M) + H(Y \mid M).
  \]
  \item \emph{Hidden entropy upper bound (\lcode{direct_injective}).} If $b \mapsto U_B(b) \setminus U_A(a)$ is injective for every $a \in A$, then
  \[
    H(Y \mid M) \;\le\; \sum_{i \in I} \mathcal{S}_i\bigl[(u,v) \mapsto u\,h(v)\bigr].
  \]
  \item \emph{Mask noise lower bound (\lcode{noise_bound}).}
  \[
    H(M \mid X) \;\ge\; \sum_{i \in I} \mathcal{S}_i\bigl[(u,v) \mapsto u\,\varphi(2v)\bigr].
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For every $S \subseteq I$ with $i \notin S$, summing \eqref{eq:recover-raw} against $\1_{i \notin U_A(a)}$ gives
\[
  Z_A(S \cup \{i\}) \;=\; \sum_{a \in A} x_a\,\1_{S \cap U_A(a) = \emptyset}\,\1_{i \notin U_A(a)} \;=\; Z_A(S)\,\alpha_i(S),
\]
and symmetrically $Z_B(S \cup \{i\}) = Z_B(S)\,\beta_i(S)$, unconditionally for all $S$ (including when $Z_A(S) = 0$ or $Z_B(S) = 0$). Therefore
\[
  \mu(S \cup \{i\}) \;=\; 2^{|S|+1} Z_A(S \cup \{i\}) Z_B(S \cup \{i\}) \;=\; \mu(S) \cdot 2\,\alpha_i(S)\,\beta_i(S).
\]
Summing over all $S \subseteq I$ with $i \notin S$ gives $q_i = \sum_{S : i \notin S} \mu(S \cup \{i\}) = \mathcal{S}_i[(u,v) \mapsto 2uv]$.

(b) Because the marginal law of $X$ is uniform on $A$, $H(X) = \ln|A|$. Expanding $H(X, M)$ in both orders gives $\ln|A| + H(M \mid X) = H(X) + H(M \mid X) = H(M) + H(X \mid M)$. The second identity is symmetric.

(c) Fix any mask $S \subseteq I$ and any $a \in A$. Because $b \mapsto U_B(b) \setminus U_A(a)$ is injective, the indicator bits $(\1_{i \in U_B(b)})_{i \notin U_A(a)}$ uniquely determine $b$. By subadditivity of entropy for the distribution $P_B(\cdot \mid S)$ across coordinates $i \notin U_A(a)$,
\[
  H\bigl(P_B(\cdot \mid S)\bigr) \;\le\; \sum_{i \notin U_A(a)} h\bigl(\beta_i(S)\bigr) \;=\; \sum_{i \in I} \1_{i \notin U_A(a)}\,h\bigl(\beta_i(S)\bigr).
\]
Averaging this inequality over $a \sim P_A(\cdot \mid S)$ replaces $\1_{i \notin U_A(a)}$ by $\alpha_i(S)$, giving $H(P_B(\cdot \mid S)) \le \sum_{i \in I} \alpha_i(S)\,h(\beta_i(S))$. Taking the expectation over $S \sim \mu$ and noting that $1 \cdot h(1) = 0$ yields $H(Y \mid M) \le \sum_{i \in I} \mathcal{S}_i[(u,v) \mapsto u\,h(v)]$.

(d) First, for any probability distribution $p$ on $2^I$ (with random subset $\tilde{M} \sim p$), standard submodularity of Shannon entropy (via the chain rule, ordering $I = \{i_1,\dots,i_n\}$ and using that conditioning reduces entropy) gives
\[
  H_p(\tilde{M}) \;\ge\; \sum_{i \in I} \bigl(H_p(\tilde{M}) - H_p(\tilde{M} \setminus \{i\})\bigr).
\]
If $p$ satisfies the insertion-odds relation $p(S \cup \{i\}) = p(S)\,z_i(S)$ whenever $i \notin S$ (with $z_i(S) \ge 0$), then grouping terms into pairs $\{S, S \cup \{i\}\}$ with $i \notin S$ yields
\[
  H_p(\tilde{M}) - H_p(\tilde{M} \setminus \{i\})
  \;=\; \sum_{S : i \notin S} \bigl(p(S) + p(S)z_i(S)\bigr)\,h\!\left(\frac{z_i(S)}{1 + z_i(S)}\right)
  \;=\; \sum_{S : i \notin S} p(S)\,\varphi\bigl(z_i(S)\bigr),
\]
using the identity $(1+z)\,h(z/(1+z)) = (1+z)\ln(1+z) - z\ln z = \varphi(z)$.

Now fix $a \in A$ and apply this bound to the conditional law $p_a(S) := \Pr(M = S \mid X = a) = |A|\,\mu(S)\,P_A(a \mid S) = |A|\,2^{|S|}\,x_a\,\1_{S \cap U_A(a) = \emptyset}\,Z_B(S)$ (by \eqref{eq:recover-raw}). For every $S \subseteq I$ with $i \notin S$, using $Z_B(S \cup \{i\}) = Z_B(S)\,\beta_i(S)$,
\[
  p_a(S \cup \{i\}) \;=\; p_a(S) \cdot \bigl(2\,\1_{i \notin U_A(a)}\,\beta_i(S)\bigr).
\]
Hence, using $\varphi(0) = 0$,
\[
  H(M \mid X = a)
  \;\ge\; \sum_{i \in I} \sum_{S : i \notin S} p_a(S)\,\varphi\bigl(2\,\1_{i \notin U_A(a)}\,\beta_i(S)\bigr)
  \;=\; \sum_{i \in I} \sum_{S : i \notin S} p_a(S)\,\1_{i \notin U_A(a)}\,\varphi\bigl(2\beta_i(S)\bigr).
\]
Averaging uniformly over $a \in A$ and using $\frac{1}{|A|} \sum_{a \in A} p_a(S)\,\1_{i \notin U_A(a)} = \mu(S)\,\alpha_i(S)$ yields $H(M \mid X) \ge \sum_{i \in I} \mathcal{S}_i[(u,v) \mapsto u\,\varphi(2v)]$.
\end{proof}

\subsection{The scalar inequality and assembly of the nonadaptive converse}

\begin{lemma}[Local scalar inequality, \lcode{local_inequality} in \lean{Scalar.lean}]\label{lem:scalar}
For every $x \in [0, 1]$,
\[
  h(x) + 2x\ln 2 \;\le\; \varphi(2x).
\]
\end{lemma}

\begin{proof}
Consider the gap function $g : [0,1] \to \R$ given by
\[
  g(x) \;:=\; \varphi(2x) - h(x) - 2x\ln 2 \;=\; (1+2x)\ln(1+2x) - x\ln x + (1-x)\ln(1-x) - 4x\ln 2
\]
(where the second equality uses $-2x\ln(2x) + x\ln x - 2x\ln 2 = -x\ln x - 4x\ln 2$ for $x > 0$, and holds directly at $x = 0$ since $0\ln 0 = 0$). Direct evaluation at the endpoints and midpoint gives
\[
  g(0) = 0, \qquad g(1/2) = 2\ln 2 - \frac{1}{2}\ln\frac{1}{2} + \frac{1}{2}\ln\frac{1}{2} - 2\ln 2 = 0, \qquad g(1) = 3\ln 3 - 4\ln 2 = \ln\frac{27}{16} > 0.
\]
The function $g$ is continuous on $[0,1]$ and differentiable on $(0,1)$, with derivative
\begin{align*}
  g'(x)
  &\;=\; 2\ln(1+2x) + 2 - (\ln x + 1) - (\ln(1-x) + 1) - 4\ln 2 \\
  &\;=\; \ln\frac{(1+2x)^2}{16\,x(1-x)}.
\end{align*}
Hence the sign of $g'(x)$ on $(0,1)$ agrees with the sign of the quadratic polynomial
\[
  (1 + 2x)^2 - 16\,x(1 - x) \;=\; 20x^2 - 12x + 1 \;=\; (1 - 2x)(1 - 10x).
\]
Therefore:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item on $(0, 1/10)$, $g'(x) > 0$, so $g$ is increasing on $[0, 1/10]$ and $g(x) \ge g(0) = 0$;
  \item on $(1/10, 1/2)$, $g'(x) < 0$, so $g$ is decreasing on $[1/10, 1/2]$ and $g(x) \ge g(1/2) = 0$;
  \item on $(1/2, 1)$, $g'(x) > 0$, so $g$ is increasing on $[1/2, 1]$ and $g(x) \ge g(1/2) = 0$.
\end{itemize}
Thus $g(x) \ge 0$ for all $x \in [0, 1]$.
\end{proof}

\begin{theorem}[Cancellative-pair bound, \lcode{cancellative_bound} in \lean{Cancellative.lean}]\label{thm:cancellative}
Let $I$ be a finite set (possibly empty), let $A, B$ be finite nonempty sets, and let $U_A : A \to 2^I$, $U_B : B \to 2^I$ satisfy that $a \mapsto U_A(a) \setminus U_B(b)$ is injective for each $b \in B$ and $b \mapsto U_B(b) \setminus U_A(a)$ is injective for each $a \in A$. Then
\[
  \ln|A| + \ln|B| \;\le\; 2\,|I|\,\ln(3/2).
\]
\end{theorem}

\begin{proof}
Construct the scaled vacant-mask joint law $(M, X, Y)$ via Lemma~\ref{lem:scaling}. First, because $h$ is concave on $[0,1]$ with $h(1/3) = \ln 3 - \frac{2}{3}\ln 2$ and $h'(1/3) = \ln 2$, its tangent line at $1/3$ satisfies
\[
  h(z) \;\le\; h(1/3) + (z - 1/3)\,h'(1/3) \;=\; \ln(3/2) + z\ln 2 \qquad (\forall z \in [0,1]).
\]
By coordinate subadditivity of $H(M)$,
\[
  H(M) \;\le\; \sum_{i \in I} h(q_i) \;\le\; |I|\ln(3/2) + \sum_{i \in I} q_i\ln 2.
\]
Second, for every $u, v \in [0,1]$, multiplying Lemma~\ref{lem:scalar} at $v$ by $u \ge 0$ gives $u\,h(v) + (2uv)\ln 2 \le u\,\varphi(2v)$. Applying Lemma~\ref{lem:vacant-mask}(a), (c), and (d),
\begin{align*}
  H(Y \mid M) + \sum_{i \in I} q_i\ln 2
  &\;\le\; \sum_{i \in I} \mathcal{S}_i\bigl[(u,v) \mapsto u\,h(v) + 2uv\ln 2\bigr] \\
  &\;\le\; \sum_{i \in I} \mathcal{S}_i\bigl[(u,v) \mapsto u\,\varphi(2v)\bigr] \;\le\; H(M \mid X).
\end{align*}
Combining the last two displays cancels $\sum_{i \in I} q_i\ln 2$ and yields
\[
  H(M) + H(Y \mid M) \;\le\; |I|\ln(3/2) + H(M \mid X).
\]
Applying the identical argument with the roles of $A$ and $B$ swapped (noting that the mask law $\mu$ is symmetric) gives
\[
  H(M) + H(X \mid M) \;\le\; |I|\ln(3/2) + H(M \mid Y).
\]
Summing these two inequalities and substituting the two chain-rule identities of Lemma~\ref{lem:vacant-mask}(b),
\begin{align*}
  \bigl(\ln|A| + H(M \mid X)\bigr) + \bigl(\ln|B| + H(M \mid Y)\bigr)
  &\;=\; \bigl(H(M) + H(X \mid M)\bigr) + \bigl(H(M) + H(Y \mid M)\bigr) \\
  &\;\le\; 2\,|I|\ln(3/2) + H(M \mid X) + H(M \mid Y).
\end{align*}
Cancelling $H(M \mid X) + H(M \mid Y)$ from both sides yields $\ln|A| + \ln|B| \le 2\,|I|\ln(3/2)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-converse} and Corollary~\ref{cor:main-gain}]
Proposition~\ref{prop:combinators}(a) gives the protocol embedding. Combining Lemma~\ref{lem:cancel} with Theorem~\ref{thm:cancellative} for $I = [n]$ (including $n = 0$, where $I = \emptyset$) gives $\ln|A| + \ln|B| \le 2n\ln(3/2)$ for every nonadaptive zero-error code $(u,v)$ of length $n$.

To deduce $\Cnf \le \ln(3/2)/\ln 2$, note first that $r = 0$ is nonadaptively achievable (taking $a = b = 1$ and the all-zero word), so the set of achievable rates is nonempty. If some $r > \ln(3/2)/\ln 2$ were nonadaptively achievable, taking $\varepsilon = \frac{1}{2}(r - \ln(3/2)/\ln 2) > 0$ and $N = 1$ in Definition~\ref{def:capacities}(3) would produce $n \ge 1$ and a nonadaptive code on $[a] \times [b]$ with $\ln a + \ln b \ge 2(r - \varepsilon)n\ln 2 > 2n\ln(3/2)$, contradicting Theorem~\ref{thm:cancellative}. Hence $\Cnf \le \ln(3/2)/\ln 2$.

Finally, in \lean{Separation.lean}, the dyadic squaring engine certifies $\ln(3/2) \le 0.405465120$ (using \lean{Grid.log_upper} with $p=3$, $q=2$, $x=405465120$). Together with the previously certified bound $\ln 2 \ge 0.69314717$, we obtain
\[
  \frac{\ln(3/2)}{\ln 2} \;\le\; \frac{0.405465120}{0.69314717} \;<\; 0.585.
\]
Combining $\Cnf < 0.585$ with Theorem~\ref{thm:main-achieve} ($\Cze \ge 0.5972$) yields
\[
  \Cnf + 0.0122 \;<\; 0.585 + 0.0122 \;=\; 0.5972 \;\le\; \Cze,
\]
completing the proof of Corollary~\ref{cor:main-gain}.
\end{proof}

\section{Lean 4 Formalization, Module Inventory, and Trust Boundary}\label{sec:formalization}

The complete proof is formalized in Lean~4 (\lean{leanprover/lean4:v4.35.0}, Mathlib commit \lean{56a005855ea17e0b0958f73ec801ae140b0a1679}) under \lean{TruthMines/Results/BlackwellFeedback/} at repository commit \lean{3d93cf6a9c2c20f209cea3c90e942c64b6782185}~\cite{truthMinesRepo}.

\subsection{Package module inventory and dependency closure}

Table~\ref{tab:inventory} lists all 15 Lean modules in \lean{TruthMines/Results/BlackwellFeedback/} (1,224 lines total) together with their principal public declarations.

\begin{table}[ht]
\centering
\caption{Inventory of all 15 modules in \lean{TruthMines/Results/BlackwellFeedback/} at pinned commit \lean{3d93cf6a9c2c20f209cea3c90e942c64b6782185} (package directory tree \lean{80eedaf6f2fbc42b7110bc9b007c932872eb4f23}).}
\label{tab:inventory}
\footnotesize
\begin{tabular}{@{}lr>{\raggedright\arraybackslash}p{10.6cm}@{}}
\toprule
Module & Lines & Principal public declarations \\
\midrule
\lean{Statement.lean} & 64 & \lcode{output}, \lcode{NoFeedback}, \lcode{NoFeedbackAchievable}, \lcode{noFeedbackCapacity}, \lcode{Claim.*} \\
\lean{Exact.lean} & 108 & \lcode{Exact}, \lcode{On}, \lcode{Exact.repeat}, \lcode{bits}, \lcode{small}, \lcode{extend}, \lcode{On.mono}, \lcode{cascade} \\
\lean{Silence.lean} & 81 & \lcode{Source}, \lcode{source_card}, \lcode{silence}, \lcode{zeros_output}, \lcode{neighbors}, \lcode{uniquely}, \lcode{degree} \\
\lean{Binomial.lean} & 93 & \lcode{messages}, \lcode{message_log}, \lcode{list_log} \\
\lean{Lists.lean} & 84 & \lcode{cylinder}, \lcode{cylinder_card}, \lcode{coloring} \\
\lean{Resolve.lean} & 90 & \lcode{Request}, \lcode{Reply}, \lcode{separate}, \lcode{by_labels}, \lcode{by_bins} \\
\lean{Union.lean} & 89 & \lcode{intersection}, \lcode{finish}, \lcode{construct} \\
\lean{Step.lean} & 84 & \lcode{slope}, \lcode{Step}, \lcode{limitSize}, \lcode{Step.enough}, \lcode{Step.yield_rate} \\
\lean{Width.lean} & 90 & \lcode{width_at}, \lcode{width}, \lcode{Realized}, \lcode{start}, \lcode{Realized.boost} \\
\lean{Rates.lean} & 81 & \lcode{lower_two}, \lcode{realized} \\
\lean{Achieve.lean} & 46 & \lcode{Realized.achievable}, \lcode{feedback_achievable}, \lcode{feedback_lower} \\
\lean{Scalar.lean} & 109 & \lcode{local_inequality} \\
\lean{Cancellative.lean} & 69 & \lcode{cancellative_bound} \\
\lean{Separation.lean} & 102 & \lcode{NoFeedback.protocol}, \lcode{silent}, \lcode{cancel}, \lcode{no_feedback_bound}, \lcode{noFeedbackCapacity_le}, \lcode{feedback_gain} \\
\lean{Solution.lean} & 34 & Public theorems proving all six \lcode{Claim.*} specifications \\
\midrule
\textbf{Total} & \textbf{1,224} & \textbf{15 package modules} \\
\bottomrule
\end{tabular}
\end{table}

Beyond Mathlib, the transitive Truth Mines import closure of \lean{Solution.lean} consists of 26 modules totaling 3,168 lines (41 Truth Mines modules / 4,392 lines combined):
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item \lean{TruthMines.Core.InformationTheory} (6 modules, 1,047 lines): \lean{BinaryMultiplyingChannel} (\lean{Word}, \lean{Talk}, \lean{talk_word}), \lean{BinaryEntropy}, \lean{FiniteEntropy}, \lean{SubsetEntropy} (\lean{phi}, \lean{odds_lower}, \lean{info_le_bits}), \lean{UniformAverage}, and \lean{DyadicLog} (\lean{Grid.log_upper}, \lean{Grid.log_lower}).
  \item \lean{TruthMines.Results.Sandglass} (9 modules, 1,132 lines): matrix scaling (\lean{Scaling}), vacant-mask coupling (\lean{Side}, \lean{Coupling}), coordinate slices (\lean{Slices}), projection (\lean{Projection}), conditional noise and chain rule (\lean{Noise}), packing (\lean{Packing}), comparison (\lean{Comparison}), and aggregation (\lean{Aggregate}).
  \item \lean{TruthMines.Results.BlackwellPerfect} (10 modules, 905 lines) and \lean{TruthMines.Results.BlackwellConverse.Statement} (1 module, 84 lines): \lean{Statement.lean} imports \lean{BlackwellPerfect.Statement} so that both the lower bound $0.5972$ and the upper bound $0.623$ refer to the identical formal capacity object \lean{TruthMines.BMC.zeroErrorCapacity}. Separately, \lean{Achieve.lean} imports \lean{BlackwellPerfect.Capacity} solely to supply a \lcode{BddAbove} proof for $\{r : \text{\lean{ZeroErrorAchievable}}\; r\}$ (via \lean{ZeroErrorAchievable.le}, with witness $0.623$) when applying \lean{le_csSup} in \lean{feedback_lower}. (As a mathematical observation not separately formalized in this package, any elementary upper bound on achievable rates would also suffice for \lcode{BddAbove}.)
\end{itemize}

\subsection{Formal theorem statements and axiom audit}

The file \lean{TruthMines/Results/BlackwellFeedback/Solution.lean} exports six public theorems matching the six \lean{Claim.*} propositions in \lean{Statement.lean}:
\begin{enumerate}[leftmargin=2em,itemsep=3pt]
  \item \lean{feedback_achievable}: $\text{\lean{ZeroErrorAchievable}}\; 0.5972$.
  \item \lean{feedback_lower}: $0.5972 \le \text{\lean{zeroErrorCapacity}}$.
  \item \lean{noFeedback_protocol}: for any nonempty types $A, B$, $n \in \N$, and encoders $u : A \to \text{\lean{Word Bool}}\; n$, $v : B \to \text{\lean{Word Bool}}\; n$ satisfying \lean{NoFeedback}~$u$~$v$, there exists a protocol $\text{\lean{Talk}}\; n\; (\lambda\, \_ \, b \mapsto b)\; (\lambda\, a \, \_ \mapsto a)$.
  \item \lean{no_feedback_bound}: for any finite nonempty types $A, B$, $n \in \N$, and encoders $u, v$ satisfying \lean{NoFeedback}~$u$~$v$, $\ln |A| + \ln |B| \le 2n \ln(3/2)$.
  \item \lean{noFeedbackCapacity_le}: $\text{\lean{noFeedbackCapacity}} \le \ln(3/2)/\ln 2$.
  \item \lean{feedback_gain}: $\text{\lean{noFeedbackCapacity}} + 0.0122 < \text{\lean{zeroErrorCapacity}}$.
\end{enumerate}

\paragraph{Verification and trust boundary.}
Running \lcode{lake build} on \lean{TruthMines.Results.BlackwellFeedback.Solution} at commit \lean{3d93cf6a9c2c20f209cea3c90e942c64b6782185} succeeds cleanly (2,334 Lake jobs), and a repository scan confirms zero occurrences of \lcode{sorry}, \lcode{admit}, custom \lcode{axiom}, \lcode{native_decide}, \lcode{implemented_by}, or \lcode{extern} in the package. Checking \texttt{\#print axioms} on all six theorems in \lean{Solution.lean} shows that each depends only on the standard Lean~4 axioms (\lcode{propext}, \lcode{Classical.choice}, \lcode{Quot.sound}), with no external oracle or compiler-trust axioms. Specifically, the natural-number floor-squaring tests underlying the logarithm certificates (\lean{Grid.upper} and \lean{Grid.lower}) are discharged by \lcode{decide +kernel} inside the Lean kernel itself, while their conversion to real logarithm inequalities (\lean{Grid.log_upper}, \lean{Grid.log_lower}) and the remaining real arithmetic are proved in Lean using standard tactics (\lcode{norm_num}, \lcode{linarith}, \lcode{field_simp}).

\bibliographystyle{plain}
\bibliography{references}

\end{document}